\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,geometry}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdfauthor={Yin Haining},pdftitle={Exponential Availability for Weak Degeneracy with Local Girth Budgets}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newenvironment{proof}[1][Proof]{\par\smallskip\noindent\textit{#1.}\ }
  {\unskip\nobreak\hfill\(\square\)\par\smallskip}
\newcommand{\heading}[1]{\begin{center}{\LARGE\bfseries #1\par}
\vspace{0.8em}Yin Haining\\[2pt]
{\small Independent Researcher}\\
{\small Contact: \href{https://orcid.org/0009-0002-0767-5417}{ORCID 0009-0002-0767-5417}}\\[2pt]
3 January 2027\end{center}}
\ifdefined\pdfglyphtounicode
\pdfglyphtounicode{summationtext}{2211 FE01}
\pdfglyphtounicode{summationdisplay}{2211 FE02}
\fi

\begin{document}
\newcommand{\Del}{\mathsf{Del}}
\newcommand{\Save}{\mathsf{DelSave}}
\newcommand{\loc}{f_G}
\heading{Exponential Availability for Weak Degeneracy\\with Local Girth Budgets}
\begin{abstract}
We study the local girth availability conjecture of Davies and
Smith-Roberge. Write $f(v)=\max\{7-g(v),2\}$, where $g(v)$ is the length
of a shortest cycle through $v$. For planar graphs with $d(v)\le f(v)+1$
we prove total availability at least $5^{n/8}$. More generally, if $L$
is the set of vertices satisfying that degree bound and $D$ counts
edges leaving $L$, the lower bound is $5^{\max(0,|L|-3D)/8}$.
Every graph of maximum degree three has availability at least $3^{n/5}$
at its local budgets, improving to $3^{9n/40}$ for planar graphs of maximum degree three. For planar graphs of girth at least five
and average degree at most $3+\rho$, where $0\le\rho<3/23$, we obtain
$3^{(3-23\rho)n/92}$ without a maximum degree hypothesis. We also
characterize exponential availability by simultaneous unit reductions of
the budgets on a linear number of vertices.
For a face with $b$ distinct boundary vertices, prescribing the first
ordinary deletion at any such vertex $p$ gives a product of at least
$(f(p)+1)3^{(b-1)/6}$.
\end{abstract}

\section{Deletion sequences and the local question}
All graphs are finite and simple. For a current nonnegative integer budget
$b$ on a graph, either of the following operations removes $v$.
\begin{itemize}
\item $\Del(v)$ decreases the budget of each remaining neighbor by one.
Its availability is $b(v)+1$.
\item $\Save(v,w)$ requires a neighbor $w$ with $b(v)>b(w)$. It exempts
$w$ from that decrease. Its availability is $b(v)-b(w)$.
\end{itemize}
Both operations require that all surviving budgets stay nonnegative.
Availability is measured immediately before removal. A graph is weakly
$f$-degenerate if a legal sequence starting at $f$ removes every vertex.
Write $A(G,f)$ for the maximum product of availabilities over such
sequences, taking zero if there is none and one for the empty graph.
Products multiply over components, since restriction to a component
preserves each of its operations. We use monotonicity under increasing
budgets \cite[Observation 1.5]{dvorak}.

Let $g_G(v)=\infty$ off all cycles and set
$\loc(v)=\max\{7-g_G(v),2\}$. For planar $G$, Davies and Smith-Roberge
\cite[Theorem 1.11 and Conjecture 1.14]{davies} prove $A(G,\loc)\ge1$
and ask for $A(G,\loc)\ge c^{|V(G)|}$ for an absolute $c>1$. Their
formulation uses geometric mean availability and allows larger budgets,
equivalently by monotonicity. Dvo\v r\'ak and Smith-Roberge
\cite[Theorem 1.3]{dvorak} prove $A(G,4)\ge2^{|V(G)|/7}$ for uniform
budget four. Their Theorem 1.10 assumes a valid canvas, including
budget at least four at interior vertices and independence of the
boundary vertices of budget two outside the marked path. General
mixed local budgets can assign two to adjacent interior vertices.
Smith-Roberge \cite[Chapters 2 and 4, Question 5.0.4]{thesis} studies
local-girth choosability and exponential counts of correspondence
colourings. For local-girth list assignments, Postle and Smith-Roberge
\cite[Theorem 6.5]{postle} give at least $5^{|V(G)|/12}$ distinct list colourings
on every planar graph. Here we bound the product along a single legal sequence
determined before a list assignment is supplied.

Our approach isolates components on which a classical weak degeneracy
argument uses at most one saving operation. This matters because a saving
operation can have availability one even with positive budget at its
source. Write $e(U)$ for the number of edges induced by $U$, and
$e(U,W)$ for the number between disjoint sets. For a graph $C$ write
$e(C)=|E(C)|$ and $n_C=|V(C)|$.

\begin{theorem}\label{th:mixed}
Let $G$ be planar, $f=\loc$, $H=\{v:d_G(v)>f(v)+1\}$,
$L=V(G)\setminus H$ and $D=e(H,L)$. Then
\[
 A(G,f)\ge 5^{\max\{0,|L|-3D\}/8}.
\]
In particular, if $H$ is empty, the lower bound is $5^{|V(G)|/8}$.
\end{theorem}
The last case allows degrees five on triangles, four at vertices of
local girth four and three elsewhere. The general bound is exponential
whenever $|H|+3D\le(1-\delta)|V(G)|$ for fixed $\delta>0$.
Section~\ref{sec:core} gives a different criterion based on the 3-core.

\section{Counting budget left at ordinary deletions}
A GDP-tree is a connected graph whose blocks are cliques or cycles,
including bridges as two-vertex cliques. We include the isolated vertex.
We record the construction in Bernshteyn and Lee
\cite[Lemmas 5.1--5.3]{bl} to keep track of its saving operations.

\begin{lemma}\label{lem:one}
Let $C$ be connected with nonnegative budgets $b(v)\ge d_C(v)-1$.
If some vertex has $b(v)\ge d_C(v)$, ordinary deletions suffice.
Otherwise, if $C$ is not a GDP-tree, one saving operation suffices.
\end{lemma}
\begin{proof}
In the first case root a spanning tree at the indicated vertex and remove
children before parents. Each nonroot loses at most its degree minus one
by the time it is removed, and the root can pay for all its neighbors.

In the remaining case $b=d_C-1$. By the contrapositive of
\cite[Lemma 5.3]{bl}, $C$ contains a connected induced nonregular
subgraph $J$ without a cut vertex. Remove vertices outside $J$ in
decreasing order of distance from $J$. Each has a later neighbor, and
vertices of $J$ retain exactly $d_J-1$ at the end. Choose adjacent $y,x$
with $d_J(y)>d_J(x)$, possible by connectivity. Perform $\Save(y,x)$.
The minimum degree in $J$ is at least two, since it is nonregular and
has no cut vertex. Thus the step is legal. In the connected graph $J-y$,
$x$ can pay its full remaining degree and all other vertices can pay at
least degree minus one. Apply the first case.
\end{proof}

Suppose $0\le b\le m$ with $m\in\{2,4\}$. Let $r_v$ be the budget at
removal, and $S$ the number of saving operations. Counting each edge
at its earlier endpoint gives
\[
 \sum_v r_v=\sum_v b(v)-e(C)+S .
\]
For a sequence from Lemma~\ref{lem:one}, let $U$ denote the sum of $r_v$
over ordinary deletions. Since a saving source uses at most $m$,
\begin{equation}\label{eq:count}
 U\ge\sum_v b(v)-e(C)-(m-1)S,\qquad
 A(C,b)\ge (m+1)^{U/m}.
\end{equation}
The second inequality follows by concavity of $\log(1+r)$ on $[0,m]$.
The bound $S\le1$ will be applied separately in each selected component.

\begin{proposition}\label{prop:subcubic}
For every graph of maximum degree at most three,
$A(G,\loc)\ge3^{|V(G)|/5}$. If $G$ is also planar,
$A(G,\loc)\ge3^{9|V(G)|/40}$.
\end{proposition}
\begin{proof}
Treat each connected component $C$ separately. If a vertex $z$ has
degree at most two, start every vertex at budget two. If $C$ is cubic
and has a triangle or a four-cycle, start one vertex $z$ on that cycle
at three and the others at two. In each case $z$ can pay its degree
and the spanning tree order rooted at $z$ uses only ordinary deletions.
Every removal budget is at most two (the cubic root finishes at zero).
Their sum is at least $2n_C-e(C)\ge n_C/2$, giving $3^{n_C/4}$.
Monotonicity transfers this bound to the local budgets.

In the remaining case $C$ is cubic of girth at least five. A leaf block
of a GDP-tree of girth at least five would contain a noncut vertex of
degree at most two. Thus Lemma~\ref{lem:one} applies with $b=2$.
The root, its three neighbors and their six further neighbors are
distinct by the girth condition, giving $n_C\ge10$.
By \eqref{eq:count}, $U\ge n_C/2-1$, so
$A(C,2)\ge3^{n_C/4-1/2}\ge3^{n_C/5}$.
When $C$ is planar the girth bound for planar graphs gives
$3n_C/2=e(C)\le5(n_C-2)/3$, so $n_C\ge20$. Thus
$n_C/4-1/2\ge9n_C/40$. The other components already have exponent
$n_C/4$, and multiplying their bounds proves the planar assertion.
\end{proof}

\section{The cost of edges incident with high degrees}
\begin{proof}[Proof of Theorem~\ref{th:mixed}]
First let $C$ be a component of $G$ contained in $L$. If $f=d_C-1$
everywhere, a GDP-tree is impossible. Indeed, in a leaf block (or the
unique block) a noncut vertex has degree at most two for a bridge or
cycle. For a clique of order three or four it has degree at most three
and belongs to a triangle, forcing $f=4$. Larger cliques violate
planarity. Each possibility contradicts equality, as does an isolated
vertex. Hence Lemma~\ref{lem:one} applies. Put
$q_C=\sum_{v\in C}(f(v)-2)$ and $m_C=\max_{v\in C} f(v)$.
Since $\sum f=2n_C+q_C$ and $\sum f\ge 2e(C)-n_C$, averaging gives
$\sum f-e(C)\ge(n_C+q_C)/2$. With no save we therefore have
$U\ge n_C/2$. With one save we lose at most $m_C-1$ from this bound,
by the edge count preceding \eqref{eq:count}. If $m_C=4$, a triangle
in $C$ ensures $q_C\ge6$. If $m_C=3$, a four-cycle ensures $q_C\ge4$.
Either covers the loss and leaves $U\ge n_C/2$, giving $A(C,f)\ge
5^{n_C/8}$ by \eqref{eq:count} with $m=4$. When $m_C=2$, the degree
bound makes $C$ subcubic. Proposition~\ref{prop:subcubic} suffices
because $3^{1/5}\ge5^{1/8}$.

Now consider all components $C$ of $G[L]$ with $D_C=e(V(C),H)>0$.
Set aside those that are GDP-trees and satisfy $d_G(v)=f(v)+1$
throughout. For each such component,
\[
 D_C=\sum_{v\in C}(f(v)+1)-2e(C)\ge n_C/2.
\]
To verify this, start at one root vertex, contributing at least three,
and add each block along its parent vertex. Each new vertex contributes
at least three before the edge charge. A bridge contributes at least
$3-2=1$. A cycle of length $k\ge5$ contributes at least
$3(k-1)-2k\ge(k-1)/2$. For a 4-cycle each new vertex contributes at
least four before the charge, giving at least four net. A triangle
or $K_4$ contributes at least $5\cdot2-6=4$ or $5\cdot3-12=3$,
respectively. These cover every block, also proving the claim when
there is only a root.

Delete $H$ together with the set-aside components by a legal sequence on
their induced subgraph. Such a sequence exists by \cite[Theorem 1.11]{davies}
because vertex deletion cannot decrease local girth. Execute its operations
with the same targets in $G$. In any other component of $G[L]$ the
remaining budget is then exactly
\[
 b(v)=f(v)-|N_G(v)\cap H|\ge d_C(v)-1.
\]
This is nonnegative, including for a remaining singleton, which must
have $f(v)\ge d_G(v)$. Hence all earlier steps were legal also on the
boundary. Each remaining component has a vertex with $b(v)\ge d_C(v)$
or is not a GDP-tree. Lemma~\ref{lem:one} now applies.

For each remaining component meeting $H$, write $q_C$ and $m_C$ as
above. Now $\sum b=2n_C+q_C-D_C$ and $\sum b\ge2e(C)-n_C$. Thus
\[
 \sum_{v\in C}b(v)-e(C)\ge(n_C+q_C-D_C)/2.
\]
If one save is used, its cost in $U$ is at most $m_C-1$. We claim
$2(m_C-1)-q_C\le2D_C$. For $D_C\ge2$, use $q_C\ge m_C-2$ and
$m_C\le4$. For $D_C=1$, the unique edge leaving $C$ is a bridge.
Every cycle through a vertex of $C$ stays in $C$. A value $m_C=4$
therefore gives $q_C\ge6$ from a triangle, and $m_C=3$ gives $q_C\ge4$
from a four-cycle. For $m_C=2$ the claim is equality.
With zero or one save, this proves $U\ge(n_C-3D_C)/2$.
Write $n_A,D_A$ for the totals in this group. By \eqref{eq:count} with
$m=4$, their contribution to $\log_5 A$ is at least
$\max\{0,n_A-3D_A\}/8$.
Write $n_Z$ for the total order of components disjoint from $H$ with
no edges to it, and $n_B,D_B$ for the set-aside totals. Adding the
first part of the proof gives
\[
 \log_5 A(G,f)\ge\frac{n_Z+\max\{0,n_A-3D_A\}}8
 \ge\frac{|L|-3D}8,
\]
since $n_B\le2D_B$ and $D=D_A+D_B$. The product is also at least one.
\end{proof}

\section{Girth at least five and the 3-core}\label{sec:core}
Consider a graph of girth at least five. Repeatedly peel a vertex of
current degree $d_i\le2$ until the 3-core $K$ remains. Let $p$ be the
number peeled and $\ell=\sum_{i=1}^p(2-d_i)$. In this section $L$ denotes
the vertices of degree exactly three in $K$. Put $X=e(L)-6|L|/5$.

\begin{theorem}\label{th:sparse}
Let $G$ have girth at least five. If every induced subgraph of $G$ is weakly 2-degenerate, then
\[
 \log_3 A(G,2)\ge \tfrac12(\ell+\max\{0,X\}).
\]
If also $2e(G)/n\le 3+\rho$ for $n=|V(G)|>0$ and $0\le\rho<3/23$,
then
\[
 A(G,2)\ge 3^{(3-23\rho)n/92}.
\]
The induced subgraph hypothesis holds for every planar graph of girth
at least five by \cite[Theorem 1.11]{davies}.
\end{theorem}
\begin{proof}
Process the core first and the peeled vertices in reverse peeling order
by ordinary deletions. At removal a peeled vertex has lost exactly $d_i$
units, since no operation in the core saves a peeled vertex. Thus this
part is legal throughout and contributes at least $3^{\ell/2}$.

Inside $K$, reserve all components $C$ of $K[L]$ that are not GDP-trees.
Delete the other vertices first by the hypothesis on induced subgraphs.
Each reserved vertex now has budget $2-(3-d_C(v))=d_C(v)-1\ge0$,
so the preceding steps were legal. By Lemma~\ref{lem:one} and
\eqref{eq:count} with $m=2$, its component yields
$U_C\ge e(C)-n_C-1\ge e(C)-6n_C/5$, since it contains a cycle and
$n_C\ge5$. A GDP component of $K[L]$ consists of bridges and cycles,
with no shared vertex between cycles because the maximum degree is three.
It has at most $n_C/5$ cycles and hence at most $n_C-1+n_C/5$ edges.
Thus the reserved components give total ordinary budget at least
$\max\{0,X\}$. This proves the first assertion.

Write $N=|V(K)|$, $h=N-|L|$ and $t=2e(K)-3N\ge h$. The vertices
outside $L$ in the core have degree sum $3h+t$. Bounding the cut by that
sum gives
\[
 2e(L)\ge3N-6h-t,\qquad
 X\ge 3N/10-9h/5-t/2\ge (3N-23t)/10.
\]
Since $e(G)=e(K)+2p-\ell$ and $n=N+p$,
$t\le \rho N-(1-\rho)p+2\ell$.
With $\alpha=(3-23\rho)/10>0$ this gives
\[
 X\ge\alpha N+\tfrac{23}{10}(1-\rho)p-\tfrac{23}5\ell
 \ge\alpha n-\tfrac{23}5\ell.
\]
Consequently $\ell+\max\{0,X\}\ge\ell+(5/23)X\ge5\alpha n/23$.
This argument includes the empty core.
\end{proof}

\begin{corollary}\label{cor:cut}
Under the hypotheses of Theorem~\ref{th:sparse}, if $G$ has minimum
degree at least three, let $D=e(L,V(G)\setminus L)$. Then
\[
 \log_3 A(G,2)\ge\frac{\max\{0,3|L|-5D\}}{20}.
\]
For $0\le\rho<3/23$ and average degree at most $3+\rho$, the right
side is at least $(3-23\rho)n/20$.
\end{corollary}
\begin{proof}
Here $K=G$, $\ell=0$, and $2e(L)=3|L|-D$, giving the first assertion.
Put $h=n-|L|$ and $t=2e(G)-3n$. Then $h\le t\le\rho n$ and
$D\le3h+t$. Hence $3|L|-5D\ge3n-18h-5t\ge(3-23\rho)n$.
\end{proof}

\begin{corollary}
Every graph of girth at least five and maximum average degree at most
$72/23$ is weakly 2-degenerate.
\end{corollary}
\begin{proof}
Take a counterexample minimal under induced subgraphs. A vertex of degree
at most two could be deleted last, so the graph equals its core.
A non-GDP component of the degree-three vertices could likewise be
reserved and handled by Lemma~\ref{lem:one}, after deleting its complement
by minimality. Thus all such components are GDP-trees. The set $L$ is
nonempty, since otherwise the average degree is at least four.
Each component has $e(C)\le6n_C/5-1$, so $X\le-1$.
But $t\le3N/23$ gives $X\ge0$ by the degree count above.
\end{proof}

\paragraph{A family beyond the average degree threshold.}
Identify a single vertex across $r\ge2$ copies of the dodecahedral graph.
There are $19r+1$ vertices and $30r$ edges. The maximum degree is $3r$
and the average degree tends to $60/19>72/23$. The entire graph is
its core. Each copy contributes 19 vertices to $L$ and 27 edges to
$e(L)$, so $X=21r/5$. Theorem~\ref{th:sparse} gives $3^{21r/10}$.
One can delete the common vertex and then use one saving operation
per copy, since the dodecahedral graph is 3-connected and deletion of
a vertex leaves a nonregular graph. For $r=20$ a direct replay on 381
vertices gives 20 savings and 121 operations of availability at least two.

\section{Simultaneously reducing budgets}
The high-availability operations in a sequence can be used to shorten
lists \cite[Observation 1.4]{dvorak}. The following statement stays
within weak degeneracy itself and also quantifies the converse.

\begin{proposition}\label{prop:reduce}
Suppose $G$ is weakly $f$-degenerate with $0\le f\le4$.
Let $r$ be the largest size of $R$ such that $f-\mathbf1_R$ is
nonnegative and $G$ is weakly $(f-\mathbf1_R)$-degenerate.
Then
\[
 3^{r/2}\le A(G,f)\le5^r .
\]
\end{proposition}
\begin{proof}
In an optimal sequence take every vertex removed with availability at
least two. Each such vertex has budget at least one at removal and hence
at every earlier step while present. Lower all their initial budgets by
one and replay unchanged. A saving source that loses one had a gap of at
least two, and lowering a target never hurts the strict comparison. The
sequence remains legal. Thus at most $r$ factors exceed one, each at
most five.

Conversely take a witnessing sequence on the reduced budgets. Replay it
at $f$, tracking the extra unit initially at each vertex of $R$.
As in the monotonicity argument of \cite[Observation 1.5]{dvorak},
replace a saving operation by an ordinary deletion if the target still
has its extra unit. It can pay for this decrement. The source had
positive reduced budget, so this operation has availability at least
two. In every other case keep the operation unchanged. It is legal, and
if the source still has its extra unit, availability increases by one.
Each extra unit disappears at the removal of its vertex or when it pays
for a replaced saving operation. A single step consumes at most two
units. A step consuming one contributes at least two. A step consuming
two is a replacement with an extra unit at its source. Its reduced
source budget was already at least one, so the new ordinary deletion
has availability at least three. A step consuming $k$ units therefore
contributes at least $3^{k/2}$. Multiplication gives the lower bound.
\end{proof}
Consequently the local conjecture is equivalent to the existence of a
uniform $\delta>0$ allowing simultaneous decreases at $\delta n$ or more
vertices in every planar graph with its minimum local budgets.

\begin{corollary}\label{cor:face}
Let a face of a plane graph have $b\ge1$ distinct boundary vertices.
For every such vertex $p$ there is a legal sequence starting with
$\Del(p)$ whose product is at least
\[
 (\loc(p)+1)\,3^{(b-1)/6}.
\]
In particular $A(G,\loc)\ge3^{1+(b-1)/6}$.
\end{corollary}
\begin{proof}
Make the chosen face outer and put $P=\{p\}$. Among its other boundary
vertices, let $S$ contain all vertices of local girth three or four.
The remaining vertices other than $p$ induce an outerplanar graph.
A largest class in a proper three-colouring gives an independent
set $I$ of at least one third of those vertices. Put $R=S\cup I$.
Then $p\notin R$ and $|R|\ge(b-1)/3$.

Write $f=\loc$ and $f'=f-\mathbf1_R$. In the notation of
\cite[Definitions 2.4--2.7 and Theorem 2.8]{davies},
$(G,P,I,\varnothing,f')$ is a canvas: $P$ is an acceptable singleton,
$I$ consists of independent boundary vertices of local girth at least
five and budget one, and the other boundary budgets off $P$ are
at least three on triangles and at least two elsewhere. The interior
budgets are unchanged. All exceptions to the theorem have at least
three vertices in $P$. Thus $G-p$ has a legal sequence from the residual
budget $f'(v)-\mathbf1_{v\sim p}$.

Now begin at the original budget $f$. The ordinary deletion of $p$
is legal since every neighbor starts with at least two units; its
availability is exactly $f(p)+1$. It leaves
$h(v)=f(v)-\mathbf1_{v\sim p}$ on $G-p$. We have $0\le h\le4$, and the
canvas residual above is exactly $h-\mathbf1_R$. By budget
monotonicity $G-p$ is weakly $h$-degenerate. Applying
Proposition~\ref{prop:reduce} on $G-p$ gives a continuation of product
at least $3^{|R|/2}$. The empty continuation has product one. Multiplying
by the first factor gives the claim, since $f(p)\ge2$.
\end{proof}

\paragraph{Why total surplus alone can fail.}
In $K_4$ minus an edge, give the adjacent degree-three vertices $a,b$
budget two and the other vertices $c,d$ budget one. The surplus
$\sum f-e$ is one, but the maximum product is one. Indeed, deleting
$c$ ordinarily leaves a triangle of unit budgets, which cannot be
finished. Deleting $a$ ordinarily leaves a path with budgets $(0,1,0)$,
also impossible to finish. By symmetry the only viable start is
$\Save(a,c)$ up to relabeling. The path now has center $b$ of budget
one and leaves $c,d$ of budgets one and zero. Deleting $c$ ordinarily
leaves an edge with two zero budgets. The viable next steps are
$\Save(b,d)$, leaving two isolated vertices of budget zero, and
$\Del(d)$, leaving the edge $bc$ with budgets zero and one. On that
edge either delete $b$ ordinarily or save $b$ when deleting $c$,
then delete the remaining zero-budget vertex. Every factor is one. Disjoint copies
give linear surplus. These budgets are below the local girth requirement.
For that requirement, graphs with many edges across the cut in
Theorem~\ref{th:mixed} and little gain from peeling or the degree-three
subgraph remain outside our exponential estimates.

\section*{Reproducibility}
From the accompanying numerical archive, run
\texttt{python -I -B check\_all.py} with NetworkX and Node.js
installed. The scripts check finite graph instances and the
glued-dodecahedron examples. The face check tests 1,767 prescribed
first deletions across 479 faces in the selected embeddings of 129 graphs.

\section*{Acknowledgment and license}
This work was carried out using OpenAI Codex on Pangpang Research, an AI4Science platform developed by the author. Codex helped draft and organize the proofs, write the finite graph checks, and compare computed availability products with the bounds.

\noindent This manuscript is licensed under the \href{https://creativecommons.org/licenses/by-sa/4.0/}{Creative Commons Attribution-ShareAlike 4.0 International License (CC BY-SA 4.0)}.

\end{document}